\documentclass[11pt]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=blue]{hyperref}
\hypersetup{pdftitle={The prime congruence in Sun's A179537 conjecture},
pdfauthor={Riley Sturgill},
pdfsubject={An elementary proof and Lean formalization of Sun's A179537 prime congruence}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\LL}{\mathcal L}
\newcommand{\EE}{\mathsf E}
\newcommand{\leg}[2]{\left(\frac{#1}{#2}\right)}
\title{The prime congruence in Sun's A179537 conjecture}
\author{Riley Sturgill}
\date{October 4, 2026}
\begin{document}
\begin{abstract}
We prove the prime-square congruence conjectured by Zhi-Wei Sun for
the central binomial sequence OEIS A179537. The argument evaluates
alternating sums through a finite algebraic Euler functional. An explicit
cubic polynomial certificate gives a reciprocal central binomial evaluation
for the first-order correction. Combining it with Andersen's finite
identity and quadratic reciprocity proves the congruence for every prime,
including the prime $7$. We also give finite telescoping identities suitable
for a direct formalization in Lean 4. The exact repository statement is
proved in a single Lean file, whose dependency audit uses only the standard
Lean axioms. The separate divisibility conjecture
for arbitrary positive integers is outside the result proved here.
\end{abstract}
\maketitle

\section{Introduction}

The problem addressed here is \texttt{OeisA179537.conjecture4} in the
\href{https://github.com/google-deepmind/formal-conjectures/blob/89294ea02bd7cd678d59984add52cb4baef3dbf4/FormalConjectures/OEIS/179537.lean}{Formal Conjectures repository},
where the cited revision tags it as \emph{research open}. It is the prime-modulus part of
Sun's Conjecture 5.7(ii) in \cite{sun10}. Define
\[
 A_k=\sum_{j=0}^{\lfloor k/2\rfloor}
       \binom{k}{2j}^{\!2}\binom{2j}{j}^{\!2}(-16)^j.
\]
This agrees with the definition
$\sum_j\binom{k}{j}^2\binom{k-j}{j}^2(-16)^j$, because
$\binom{k}{j}\binom{k-j}{j}=\binom{k}{2j}\binom{2j}{j}$.

\begin{theorem}\label{main}
For every prime $p$,
\[
 \boxed{\displaystyle
 \sum_{k=0}^{p-1}(42k+37)(-1)^k A_k
 \equiv p\left(21\leg{p}{7}+16\right)\pmod{p^2}.}
\]
Here $\leg{p}{7}$ is the Legendre symbol, including the value $0$ at $p=7$.
In particular, the theorem proves the full statement of the repository's
\texttt{conjecture4}, which excludes $p=7$.
\end{theorem}

The proof below is unconditional and uses explicit polynomial identities.
It does not establish the separate all-$n$ divisibility statement
\texttt{conjecture3}. The identity used in Lemma~\ref{andersen} is a known
identity due to Kasper Andersen, recorded by Sun \cite[Lemma 4.5]{sun11};
an elementary telescoping verification is included.

\section{The algebraic Euler functional}

For a polynomial $f\in\mathbb Q[x]$, let
$\EE f(x)=f(x+1)$ and $\Delta=\EE-1$. Define the Euler functional
\begin{equation}\label{Ldef}
 \LL(f)=\bigl((1+\EE)^{-1}f\bigr)(0)
       =\sum_{r=0}^{\deg f}\frac{(-1)^r}{2^{r+1}}\Delta^r f(0).
\end{equation}
The inverse exists on every space of polynomials of bounded degree:
$1+\EE=2+\Delta$, with $\Delta$ nilpotent. Thus this is a finite algebraic
definition, not an assertion that an infinite alternating series converges.
It has the identities
\begin{equation}\label{Lproperties}
 \LL(f)+\LL(\EE f)=f(0),\qquad
 \LL\bigl(f(-1-x)\bigr)=\LL(f).
\end{equation}
For the second identity, it suffices to compare the coefficients of the
formal parameter $t$ in
\[
 \LL(e^{tx})=\frac1{1+e^t},\qquad
 \LL(e^{t(-1-x)})=\frac{e^{-t}}{1+e^{-t}}=\frac1{1+e^t}.
\]
The first expression follows directly from $(1+\EE)e^{tx}=(1+e^t)e^{tx}$.

\begin{lemma}\label{finite}
Let $p$ be an odd prime and let $f$ have coefficients in
$\mathbb Z_{(p)}=\{a/b\in\mathbb Q:p\nmid b\}$. Then
\[
 \sum_{k=0}^{p-1}(-1)^k f(k)
 \equiv 2\LL(f)+p\LL(f')\pmod{p^2}.
\]
Congruences here and below between such rational numbers are interpreted
in $\mathbb Z_{(p)}$.
\end{lemma}
\begin{proof}
The exact finite operator identity for odd $p$ is
\[
 \sum_{k=0}^{p-1}(-\EE)^k=(1+\EE^p)(1+\EE)^{-1}.
\]
Evaluating at $0$ gives the sum as
$\LL(f)+\LL(f(x+p))$. Ordinary polynomial expansion gives
$f(x+p)\equiv f(x)+pf'(x)\pmod{p^2}$ coefficient by coefficient.
Equation~\eqref{Ldef} preserves this congruence, since its only additional
denominators are powers of $2$.
\end{proof}

\begin{lemma}\label{Euler}
Put
\[
 P_m(x)=\binom{x}{m}^{\!2}
       =\frac{\prod_{r=0}^{m-1}(x-r)^2}{(m!)^2}.
\]
For $m=2j$ and $c_j=\binom{2j}{j}$,
\begin{align}
 \LL(P_{2j})&=\frac{(-1)^j c_j}{2^{4j+1}},\label{alpha}\\
 \LL(P_{2j}')&=0,\qquad
 \LL(xP_{2j})=\frac{2j-1}{2}\LL(P_{2j}),\label{symmetries}\\
 \LL\bigl((xP_{2j})'\bigr)&=\frac{(-1)^j}{2c_j}.\label{H}
\end{align}
\end{lemma}
\begin{proof}
For any polynomial $f$, its ordinary generating function
$\Phi_f(z)=\sum_{k\ge0} f(k)z^k$ is rational with its only possible pole at
$z=1$. Evaluation at $z=-1$ agrees with $\LL(f)$: the relation
$\Phi_{\EE f}(z)=(\Phi_f(z)-f(0))/z$ gives the first identity in
\eqref{Lproperties}, which determines the functional uniquely.
The squared-binomial generating function is
\[
 \sum_{k\ge0}\binom{k}{m}^{\!2}z^k
 =\frac{z^m}{(1-z)^{2m+1}}
   \sum_{r=0}^{m}\binom mr^{\!2}z^r.
\]
For completeness, count ordered pairs of $m$-element subsets of a
$k$-element set according to their union size $m+r$ to obtain
\[
 \binom{k}{m}^2
 =\sum_{r=0}^m\binom{k}{m+r}\binom{m+r}{r}\binom mr.
\]
Summing in $k$ and factoring out $z^m$ gives the numerator
$\sum_{r=0}^m\binom mr\binom{m+r}{r}z^r(1-z)^{m-r}$ over
the denominator shown above. To simplify it, use Vandermonde's identity
$\binom{m+r}{r}=\sum_{t=0}^r\binom mt\binom rt$ and
$\binom mr\binom rt=\binom mt\binom{m-t}{r-t}$.
The binomial theorem then reduces that numerator to
$\sum_{t=0}^m\binom mt^2z^t$, proving the displayed generating function.
It follows, on putting $m=2j$ and $z=-1$, that
\[
 \LL(P_{2j})=2^{-4j-1}\sum_{r=0}^{2j}(-1)^r\binom{2j}{r}^{\!2}
            =2^{-4j-1}(-1)^j\binom{2j}{j}.
\]
The last equality is the coefficient of $t^{2j}$ in
$(1+t)^{2j}(1-t)^{2j}=(1-t^2)^{2j}$.

If $f(0)=\cdots=f(m-1)=0$ and $m$ is even, the finite operator identity
implies $\LL(f(x+m))=\LL(f)$. Both $P_m'$ and $xP_m$ have these zeros.
Also
\[
 P_m(m-1-x)=P_m(x),\qquad
 P_m'(m-1-x)=-P_m'(x).
\]
Combining translation with the reflection in \eqref{Lproperties} proves
$\LL(P_m')=-\LL(P_m')$, and
$\LL(xP_m)=(m-1)\LL(P_m)-\LL(xP_m)$. This gives
\eqref{symmetries}. The same conclusions for $m=0$ follow directly.

It remains to prove the reciprocal-binomial identity \eqref{H}.
Define the explicit cubic
\[
 \begin{split}
 C_m(x)={}&4x^3-(14m+20)x^2\\
          &+(16m^2+44m+28)x-(5m^3+18m^2+18m+4),
 \end{split}
\]
and the polynomial
\[
 R_m(x)=
 \frac{(x-m)^2P_m(x)C_m(x)}{2(m+1)(m+2)^2}.
\]
Direct expansion gives the following identity in the two indeterminates
$m,x$:
\begin{equation}\label{certificate}
 \begin{split}
 &(x-m)^2C_m(x)+(x+1)^2C_m(x+1)\\
 &\quad=4(2x-m-1)(x-m)^2(x-m-1)^2\\
 &\qquad\quad+(m+1)(m+2)^3(2x-m+1).
 \end{split}
\end{equation}
Using $P_{m+2}(x)/P_m(x)
 =(x-m)^2(x-m-1)^2/((m+1)^2(m+2)^2)$, it says precisely
\begin{equation}\label{Ridentity}
 \begin{split}
 R_m(x)+R_m(x+1)
 ={}&4(m+1)\left(x-\frac{m+1}{2}\right)P_{m+2}(x)\\
   &+(m+2)\left(x-\frac{m-1}{2}\right)P_m(x).
 \end{split}
\end{equation}
There is a double zero of $R_m$ at $x=0$ for every $m\ge0$:
for $m\ge1$ it comes from $P_m$, and for $m=0$ it comes from $(x-m)^2$.
In particular $R_m'(0)=0$.

Differentiate \eqref{Ridentity} and apply $\LL$. The left side is
$R_m'(0)=0$. For even $m$, the terms involving $\LL(P_m')$ and
$\LL(P_{m+2}')$ vanish by \eqref{symmetries}. Therefore, with
$H_m=\LL((xP_m)')$,
\[
 4(m+1)H_{m+2}+(m+2)H_m=0\qquad(m\ {\rm even}).
\]
Since $H_0=\LL(1)=1/2$ and
$c_{j+1}/c_j=2(2j+1)/(j+1)$, induction yields
$H_{2j}=(-1)^j/(2c_j)$, as required.
\end{proof}

\section{Alternating binomial congruences}

\begin{lemma}\label{binomial}
Let $p$ be an odd prime and $0\le j\le(p-1)/2$. Then
\begin{align*}
 \sum_{k=0}^{p-1}(-1)^k\binom{k}{2j}^{\!2}
 &\equiv \frac{(-1)^j c_j}{2^{4j}}\pmod{p^2},\\
 \sum_{k=0}^{p-1}k(-1)^k\binom{k}{2j}^{\!2}
 &\equiv \frac{(2j-1)(-1)^j c_j}{2^{4j+1}}
          +\frac{p(-1)^j}{2c_j}\pmod{p^2}.
\end{align*}
\end{lemma}
\begin{proof}
Apply Lemma~\ref{finite} to $P_{2j}$ and $xP_{2j}$, then use
Lemma~\ref{Euler}. The coefficients of these polynomials are $p$-integral
because $2j<p$. The displayed denominators are also $p$-integral,
since $p\nmid c_j$ in this range.
\end{proof}

\section{Andersen's finite identity}

\begin{lemma}[Andersen's finite identity]\label{andersen}
For every integer $n\ge1$,
\begin{equation}\label{Tidentity}
 T_n:=\sum_{j=0}^{n-1}(21j+8)c_j^3
 =4n\binom{2n}{n}\sum_{j=0}^{n-1}\binom{n+j-1}{j}^{\!2}.
\end{equation}
Consequently $T_p\equiv8p\pmod{p^2}$ for every prime $p$.
\end{lemma}
\begin{proof}
Write $B_n=\sum_{j=0}^{n-1}b_{n,j}$, where
$b_{n,j}=\binom{n+j-1}{j}^2$, and put
$r_n(j)=j^2(2j+3n)/n^2$. The elementary certificate
\[
 r_n(j+1)\frac{(n+j)^2}{(j+1)^2}-r_n(j)
 =2(2n+1)\frac{(n+j)^2}{n^2}-n
\]
implies, after multiplication by $b_{n,j}$ and summation from $j=0$
to $n-1$,
\[
 2(2n+1)B_{n+1}-nB_n
 =\frac{21n+8}{4}\binom{2n}{n}^{\!2}.
\]
Indeed the boundary term is
$r_n(n)b_{n,n}=5n\binom{2n}{n}^2/4$, and the extra term in $B_{n+1}$
is $\binom{2n}{n}^2$.

Since $\binom{2n+2}{n+1}/\binom{2n}{n}=2(2n+1)/(n+1)$, the expression
$4n\binom{2n}{n}B_n$ has successive difference $(21n+8)c_n^3$.
Its value at $n=1$ is $8$. This proves \eqref{Tidentity} by induction.

For $1\le j<p$, $\binom{p+j-1}{j}$ is divisible by $p$, so
$B_p\equiv1\pmod p$. Also
$\binom{2p}{p}=2\prod_{r=1}^{p-1}(p+r)/r\equiv2\pmod p$.
Equation~\eqref{Tidentity} now gives $T_p\equiv8p\pmod{p^2}$.
\end{proof}

\section{Proof of the prime congruence}

\begin{proof}[Proof of Theorem~\ref{main}]
First let $p\ge5$ be prime and $h=(p-1)/2$. Put
\[
 U_p=\sum_{k=0}^{p-1}(-1)^k A_k,\qquad
 V_p=\sum_{k=0}^{p-1}k(-1)^k A_k.
\]
Interchange the finite $k,j$ sums and multiply the two congruences in
Lemma~\ref{binomial} by $c_j^2(-16)^j$. The signs and powers of $2$
cancel, giving
\begin{align}
 U_p&\equiv\sum_{j=0}^{h}c_j^3\pmod{p^2},\label{U}\\
 2V_p&\equiv\sum_{j=0}^{h}(2j-1)c_j^3
              +p\sum_{j=0}^{h}c_j16^j\pmod{p^2}.\label{V}
\end{align}
Thus the sum in the theorem is congruent to
\begin{equation}\label{reduction}
 \sum_{j=0}^{h}(42j+16)c_j^3
       +21p\sum_{j=0}^{h}c_j16^j\pmod{p^2}.
\end{equation}

For $h<j<p$, the central binomial coefficient $c_j$ is divisible by $p$.
Hence the first sum in \eqref{reduction} is $2T_p$ modulo $p^2$, and
Lemma~\ref{andersen} makes it $16p$ modulo $p^2$.

For the remaining sum, the elementary congruence
$\binom{h}{j}\equiv(-1)^j c_j/4^j\pmod p$ yields
\[
 \sum_{j=0}^{h}c_j16^j
 \equiv\sum_{j=0}^{h}\binom hj(-64)^j
 =(1-64)^h=(-63)^h\pmod p.
\]
Euler's criterion and quadratic reciprocity give
\[
 (-63)^h\equiv\leg{-63}{p}
             =\leg{-7}{p}=\leg{p}{7}\pmod p.
\]
The factor $9$ can be removed because $p\ne3$.
At $p=7$ both symbols in the last equality are $0$, so this case is
included as well.
Substituting in \eqref{reduction} proves the assertion for all $p\ge5$.

Finally, $A_0=A_1=1$ and $A_2=-63$. At $p=2$, the sum is $-42$,
which is $2$ modulo $4$, just as $2(21+16)$ is.
At $p=3$, the sum is $-7665$, which is $3$ modulo $9$, just as
$3(-21+16)$ is. This completes the proof.
\end{proof}

\section{Finite certificates and formal verification}

There is a direct finite-sum version of the Euler-functional argument,
which avoids rational polynomial inverses in the formal development.
Write
\[
 U_m=\sum_{k=0}^{p-1}(-1)^kP_m(k),\qquad
 W_m=\sum_{k=0}^{p-1}(-1)^k(2k-m+1)P_m(k).
\]
For $m+2<p$, one has
\begin{equation}\label{finite-recurrences}
 4(m+2)U_{m+2}+(m+1)U_m\equiv0,\qquad
 4(m+1)W_{m+2}+(m+2)W_m\equiv0\pmod{p^2}.
\end{equation}
To verify the first recurrence, set
\[
 Q_m(x)=(2m+4)x^2-(6m^2+20m+16)x
       +(5m^3+23m^2+34m+16).
\]
Its exact polynomial certificate is
\[
 \begin{split}
 &(x-m)^2Q_m(x)+(x+1)^2Q_m(x+1)\\
 &\quad=4(m+2)(x-m)^2(x-m-1)^2+(m+1)^3(m+2)^2.
 \end{split}
\]
Therefore the polynomial
\[
 G_m(x)=\frac{(x-m)^2P_m(x)Q_m(x)}{(m+1)^2(m+2)^2}
\]
satisfies $G_m(x)+G_m(x+1)=4(m+2)P_{m+2}(x)+(m+1)P_m(x)$.
The cubic certificate \eqref{certificate} similarly gives the second
recurrence after using
\[
 F_m(x)=\frac{(x-m)^2P_m(x)C_m(x)}{(m+1)(m+2)^2}.
\]
For either certificate, the finite alternating telescope is
\[
 \sum_{k=0}^{p-1}(-1)^k\bigl(G(k)+G(k+1)\bigr)
 =G(0)+G(p).
\]
Both endpoints vanish modulo $p^2$. At zero there is a double zero;
at $p$, either $m=0$ and the factor $(p-m)^2$ suffices, or
$1\le m<p$ and $p\mid\binom pm$. All denominators are coprime to $p$.
This proves \eqref{finite-recurrences}.

For odd $p$, the initial values are $U_0=1$ and $W_0=p$.
Together with the central binomial recurrence, induction gives
\[
 16^jU_{2j}\equiv(-1)^jc_j,\qquad
 c_jW_{2j}\equiv(-1)^jp\pmod{p^2}\quad(2j<p).
\]
These formulas imply exactly the reduction \eqref{reduction}.

\medskip
\noindent\textbf{Kernel-checked formalization.}
The companion file \texttt{SunA179537Conjecture4.lean} contains the complete
formal proof and imports only Mathlib. It was checked with Lean 4.33.1 and
Mathlib v4.33.1, revision \texttt{0df444a3} \cite{mathlib}.
The sequence definition and the signature of
\texttt{OeisA179537.}\allowbreak\texttt{conjecture4} agree with the upstream file at revision
\texttt{89294ea0}, modulo whitespace \cite{formalconjectures}.
All auxiliary lemmas are included in this one file. In particular,
Andersen's identity is proved from its finite certificate, and the
character calculation uses Mathlib's proved versions of Euler's criterion
and quadratic reciprocity.

The theorem for every prime is
\texttt{SunA179537Conjecture4.prime\_congruence}.
The exact repository statement is exported as
\texttt{OeisA179537.}\allowbreak\texttt{conjecture4}.
For both declarations, \texttt{\#print axioms} reports precisely
\[
 \texttt{[propext, Classical.choice, Quot.sound]}.
\]
There is no \texttt{sorry}, custom axiom, or \texttt{native\_decide} in the
file. The small-prime cases use ordinary kernel-checked computation.
To reproduce the check, place the file in a Mathlib v4.33.1 environment and run
\begin{verbatim}
lake env lean SunA179537Conjecture4.lean
\end{verbatim}
The file ends with the two axiom-audit commands. The paper's first proof
uses the Euler functional; the formal development follows the equivalent
finite-certificate proof given in this section.

The independent standard-library Python checker verifies the original
cubic certificate and Andersen's telescoper as symbolic identities, then
checks the Euler formulas and the original congruence in finitely many
cases. The finite checks are sanity checks; the preceding argument proves
the congruence for every prime. No claim of publication priority is made.

\section*{Related work and availability (December 18, 2026)}
The October manuscript refers to the cited snapshot of Formal Conjectures.
For other proofs of the congruence for $p\ne7$, see
\href{https://lefttosolve.com/p/OeisA179537.conjecture4}{PetrouilFan, Left to Solve, November 28, 2026}
and \href{https://github.com/google-deepmind/formal-conjectures/pull/8673}{wiseguy325, Formal Conjectures, pull request 8673, November 29, 2026}.
The present proof uses a finite Euler functional and an explicit cubic identity.
This deposit contains the mathematical manuscript only. The companion code
described above is outside the deposit.

\section*{Acknowledgment of AI assistance}
This work was developed with OpenAI Codex. The AI system assisted with
mathematical exploration, discovery and exact verification of telescoping
certificates, preparation of the exposition, and development of the Lean
formalization. Riley Sturgill is the author of this paper.

\end{document}